\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Stable matchings at order eight]{The maximum number of stable matchings at order eight}
\author{Nazeeh Abdul-Hadi}
\date{December 11, 2026, revised December 17, 2026}

\hypersetup{pdftitle={The maximum number of stable matchings at order eight},
pdfauthor={Nazeeh Abdul-Hadi}}
\begin{document}
\raggedbottom
\begin{abstract}
We give an alternative computer-assisted proof that the maximum number of stable
matchings with eight participants on each side and complete strict
preferences is \(268\). At an antichain of four disjoint swaps, we
adjoin the swaps to each outward rotation history. The two resulting
histories inherit the ranks of the corresponding intervals of the cut
lattice. Applying whole-market bounds to these intervals reduces the
remaining enumeration to 59 threshold comparisons. For powers of two from sixteen onward, we prove
a strict bound below the Irving--Leather count whenever a full swap
cut admits a decomposition on each side into blocks of at most
four swaps, with at most 29 outward participations per four-swap
block. The unrestricted
conjecture at these larger orders remains open.
\end{abstract}
\maketitle

\section{Introduction}

A profile of order \(n\) consists of two sets of \(n\) participants, called
men and women, each with a strict total order on the opposite set. A
matching is a bijection. A man and a woman form a blocking pair if
each prefers the other to the partner assigned by the matching.
A matching is stable if it has no blocking pair. Let \(M(n)\) be the
maximum number of stable matchings over all such profiles.

Irving and Leather~\cite{IL} gave a construction at powers of two.
In the notation of Thurber~\cite[\S2]{Thurber}, its counts satisfy
\begin{equation}\label{eq:rec}
 a_0=1,\qquad a_1=2,\qquad
 a_{k+2}=3a_{k+1}^2-2a_k^4 \quad(k\geq 0).
\end{equation}
The conjecture is \(M(2^k)=a_k\) for all \(k\geq 0\). The first four
terms are \(1,2,10,268\). A computer-assisted argument of
Johnson~\cite{Johnson}, posted on November 30, 2026, gives the fourth
term; this paper obtains the same value by separate computer-assisted
code.

\begin{theorem}\label{thm:eight}
For complete strict preferences, \(M(8)=268\).
\end{theorem}

\subsection{Prior work}
For the rotation representation of stable matchings see Irving and
Leather~\cite{IL} and Gusfield and Irving~\cite{GI}. Recent
general bounds include those of Kawarabayashi, Wada and
Yoneda~\cite{KWY} and Ghorbani and Mnich~\cite{GM}. The latter give
a finite bound in terms of the numbers of stable partners. Their
estimate enters the budget tables used below. Johnson~\cite{Johnson}
uses a search along chains of ten full cuts and an overlapping
window argument when there are at most seventeen cuts. Both
approaches exploit the lattice of full cuts. Here we estimate
the two sides of one cut by applying bounds for smaller
intervals in the same lattice.
The public formal reduction~\cite{R2} separates the construction
from the upper bound. An asymptotic estimate alone does not settle
the finite equalities in~\eqref{eq:rec}.

Preliminary computations in our archive~\cite{archive}
gave \(268\leq M(8)\leq278\) and showed that an excess would require
all 64 partnerships. We use that restriction in one replay. Our
main calculation uses a weaker collection of prior bounds and
checks all smaller partnership budgets as well. The key observation
is that each half of a cut, together with the cut itself, is an
instance of the same counting problem on rotation histories.

\section{Histories and cuts}\label{sec:hist}

We recall the precise combinatorial relaxation used in the proof.
Fix a maximal chain of stable matchings from the men's optimum to
the women's optimum. Each cover cyclically reassigns the current
partners of a set of at least two men. An \emph{event} records that
cycle, and its \emph{support} is the set of men in it. The cost of a
word of events is the sum of their support sizes. Relabel the women
so that the initial matching is the identity.

\begin{definition}
A history is a word of cyclic exchanges in which a man never returns
to a partner he has left. Its event order is generated by chronological
precedence between events with intersecting supports. Write \(I(W)\)
for the number of order ideals of this poset, including the empty ideal.
\end{definition}

The rotation theorem~\cite{IL,GI} gives every rotation once along the
chain. Each man's partners occur in strict preference order. Rotations
involving that man must occur in their chain order. Thus every ideal
of the rotation poset is an ideal of the event order, and \(I(W)\)
bounds the original count from above. If \(e\) distinct partnerships
are visited, the cost is \(e-n\leq n(n-1)\). Events on disjoint
supports commute when adjacent, including with respect to the
partnerships used. Reversing the word and inverting its cycles
preserves the number of ideals.

The prior bounds on histories use this shared-participant order.
One can also realize a history by ranking visited partners in
chronological order for men and reverse chronological order for
women, appending all other partners last. In particular, every ideal
gives a stable matching. To see this, perform the ideal first in a
linear extension. If a man prefers a visited woman to his current
partner, he has already left her, and she prefers her current partner
to him. An unvisited pair cannot block. Different ideals give
different positions on some man's chain and hence different partners.
This observation also permits ordinary market bounds to be applied
to a part of a history whenever that part can be run on its own.

For even \(n=2m\), call an antichain of \(m\) swaps a \emph{cut}.
Its supports partition the men into \(m\) pairs, called units. Every
event meets some cut event. An event outside the cut cannot be both
below and above members of the cut. Consequently the strict head,
the cut and the strict tail can be performed consecutively.

\begin{lemma}\label{lem:lattice}
If cuts exist, they form a finite distributive lattice under the
participantwise order. A strict increase of cuts adds at least four
to the cost of the strict head.
\end{lemma}
\begin{proof}
Let \(A(i)\) denote the swap of cut \(A\) containing \(i\). Choose
the earlier of \(A(i)\) and \(B(i)\) on each man's chain. If a swap
is strictly earlier at one participant, it is strictly earlier at
both, since the contrary would compare two members of the other
cut. The choices therefore partition the men. If a chosen swap of
\(A\) preceded a chosen swap of \(B\), it would precede the
\(A\)-swap at a participant of the latter, a contradiction. The
reverse comparison is equally impossible. This gives the meet, and
reversal gives the join. Their strict heads are respectively the
intersection and union of the two strict heads. The heads distinguish
cuts, proving distributivity.

For comparable cuts only men whose swaps change occur in the head
difference. Their old swaps occur there, followed on each chain by
any intervening events. If just one swap changed, its two men would
have to exchange again with no other participants, repeating
partners. At least two swaps therefore change.
\end{proof}

Write \(r\) for the rank of the lattice, measured in strict steps.
All maximal chains have this length since a finite distributive
lattice is the ideal lattice of its join-irreducibles. For \(n=8\)
the terminal cut costs eight, so \(4r+8\leq56\).

\section{The marked interval identity}

At a cut \(C\), let \(W_-\) be the strict head read backwards with
cycles inverted, and \(W_+\) the strict tail read forwards. The first
starts immediately before the swaps and the second immediately
after them. For \(T\subseteq [m]=\{1,\ldots,m\}\) let \(H_\pm(T)\)
count ideals of \(W_\pm\) using only men of the units in \(T\).
Complements refer to \([m]\).

\begin{lemma}\label{lem:marked}
Prepend the swaps of \(C\) to each outward history, undoing them
first on the negative side. If \(C\) has rank \(p\) from the bottom
and \(q\) from the top, the resulting marked histories have cut
ranks \(p,q\), respectively. Their ideal counts \(P_\pm\) satisfy
\begin{align}
 P_\pm&=\sum_{T\subseteq[m]}H_\pm(T),\label{eq:P}\\
 I(W)&=\sum_{T\subseteq[m]}H_-(T^c)H_+(T).\label{eq:conv}
\end{align}
\end{lemma}
\begin{proof}
Each marked history is a segment of the original word in a suitable
linear extension, possibly reversed. It satisfies the no-return
condition. The segment is order-convex, so every path of shared-men
precedences between two retained events stays in the segment.
Its cuts are exactly the cuts in the indicated interval. Indeed,
on each participant's chain the retained events lie weakly on that
side of \(C\), and conversely a cut on that side uses only retained
events. The lower interval is dualized by reversal.

Fix the subset \(T\) of included swaps. In a marked history the
remaining selected events form precisely an outward ideal supported
on \(T\). In the original history the omitted lower events form an
ideal in the reversed order supported on \(T^c\), and the selected
upper events form an ideal supported on \(T\). These choices are
independent. On each man's chain they describe an initial segment,
which suffices because these chains generate the order. Summing gives
both formulas.
\end{proof}

Specialize to \(m=4\). There is no nonempty outward ideal on one
unit, since its first event would repeat the marked partnership.
For \(|D|=2\), put \(v_D=H_-(D)-1\) and \(w_D=H_+(D)-1\).
Two nonempty ideals in~\eqref{eq:conv} must use complementary pairs
of units. Expanding around the empty ideals gives
\begin{equation}\label{eq:marked}
 I(W)=P_-+P_+-16+L(v,w),\qquad
 L(v,w)=\sum_{|D|=2}v_Dw_{D^c}.
\end{equation}

Let \(B_j(d)\) be an upper bound for histories on eight men of
cut rank exactly \(j\) and cost at most \(d\). The side score in
the earlier computations is \(S=P-16\). If an outward word has cost
\(c\) and directional rank \(j\), Lemma~\ref{lem:marked} gives
\begin{equation}\label{eq:cap}
 S\leq B_j(c+8)-16.
\end{equation}
The index is the cost including the marks. When the input is
indexed by the number of partnerships, the index is \(c+16\).
The distinction matters because the cut is counted in both marked
histories but only once in the parent.

\section{The finite reduction}\label{sec:reduction}

\subsection{Earlier computational inputs}
We specify the numerical dependencies of the proof. All file names
in this section refer to the versioned archive~\cite{archive}. Its
replay guide links the generation procedures for the tables. These
are computer-assisted lemmas, not consequences of the rotation
representation alone.

\begin{proposition}[Input bounds]\label{prop:inputs}
For histories on eight men, width at most three gives at most 252
ideals. With a cut, the upper bounds at ranks \(0,1,2,3,4\) are,
respectively, \(252,252,252,261,266\). At rank at least nine the
bound is 268.
\end{proposition}

\begin{proof}[Proof from the archived certificates]
At width at most three, cover the order by three chains. The
certificate \texttt{sparse-width3-252.txt} checks all 390 chain
length triples \((a,b,c)\) with \((a+1)(b+1)(c+1)>252\), up to a total of 28 events. For all other triples
the product bounds the number of antichains directly. The calculation
branches on comparisons forced by mutually incomparable segments
whose disjoint participant requirements would exceed eight.
The \texttt{unique-cut.txt} and \texttt{two-cuts.txt} tables treat
one and two cuts. For the remaining low ranks we use the one- and
two-cut enumeration, and the exact surviving-cut tables of
\cite{archive}. The high-rank enumeration uses the budget of
Lemma~\ref{lem:lattice} to bound the cost outside the nine required
advances and the terminal cut by twelve. The rank-two row of
\texttt{survivor-caps.json} and the last two rows of
\texttt{rank-three-exact.txt} supply \(B_2,B_3,B_4\).
The latter rows start at eight partnerships. In particular
\(B_2(40)=172\) and \(B_3(40)=178\). The final entries give
the stated ceilings through rank four. For the other end of the
range, the unrestricted nine-advance replay in
\texttt{cut-chain-nine.txt} evaluates \(602\,204\) words and
has maximum 268. A longer chain contains a nine-step subchain.
Its two exterior intervals are allowed in this replay.
\end{proof}

\subsection{Side bounds and choice of cut}
For ranks five through eight choose a middle cut with
\[
 (p,q)\in\{(2,3),(3,3),(3,4),(4,4)\}.
\]
Let \(a,b\) be the outward costs. Then \(a\geq4p,\ b\geq4q\)
and \(a+b\leq48\). We use the upper tables generated by
\texttt{rank-survivors.py}. Each row specifies a directional rank,
cost, six labelled pair coefficients and a mask of bins exhausted
by the opposite side. A bin consists of the eight directed
cross-unit partnerships on a given pair of units. The table bounds
the side score, with the additional per-key restriction obtained
by conditioning on the first remaining event.

Here is the structure of the calculation behind these inputs.
The causal support of an event consists of the units used in its
principal ideal. Events with two causal units form an ideal and can
be moved to the beginning. Distinct supports of equal size act on
disjoint sets of men, since events on the same man are comparable.
The two-unit prefix enumeration records available partners and
the men still available for extension at each prefix ideal.
The triple bounds allocate disjoint sets of men and a common cost
budget to events with three causal units. For each nonempty set
of forced marks the surviving cuts are an upper interval of the
directional cut lattice. Its rank determines the smaller-rank
ceiling imposed on that restricted sum of coordinates. The
resulting maxima are upper bounds; they need not be realized
simultaneously.

One representative at each middle rank avoids a coefficient six
opposite a complementary coefficient at least four. To recall the
argument, a six gives two successive advances on its four men,
and a four or six gives at least one on the complementary men.
These local facts follow by the four-man cycle enumeration in
\cite{archive}. Move one step into each group in opposite
directions. The moves commute and preserve the rank. The first
group is now midway between its two advances and has coefficient
three in each direction. A pair mixing the groups cannot admit
a local advance, since distinct covers in the same direction have
disjoint changing sets by the meet property. Thus only the second
group can still have a six, opposite a three. The change can alter
\(a,b\), which is why the join ranges over all costs.

\subsection{Joining the bounds}
For each admissible pair of labelled vectors \(v,w\), take the
smaller of the table bound and~\eqref{eq:cap} on each side, obtaining
\(x,y\). Retain a row only if
\[
 16+x+y+L(v,w)\geq269.
\]
The following reduction handles 18 of these rows.

\begin{lemma}\label{lem:shift}
Suppose a rank-three side of cost twelve has coefficients six and
three on complementary pairs of units \(A,B\), and the other side
has rank three or four and coefficient three on \(B\). Then the
history has at most 262 ideals.
\end{lemma}
\begin{proof}
On four men the marked transition leaves eight possible new
partnerships. A six uses all eight; a three uses four or seven.
For the latter assertion, four ideals arise either from two
incomparable swaps or from a chain of three events. The local
enumeration tries every directed cycle of length two to four from
the identity, forbids the marked partner and earlier partners, and
stops when the ideal count reaches or exceeds four. The chain
case uses seven edges. The two threes on \(B\) must be disjoint
in actual partner labels, so both consist of two swaps. The side
of cost twelve has no changes left outside these groups.

Advance the cut to the two opposite \(B\)-swaps, retaining the
\(A\)-swaps. This is a cover by Lemma~\ref{lem:lattice}. The new
first marked history consists of two independent saturated
four-person histories with at most ten ideals each. Every internal
partnership has already occurred, so the mixed term is zero.
The other marked side has rank two or three and cost at most
\(56-16=40\). Equation~\eqref{eq:marked} now gives at most
\(100+178-16=262\).
\end{proof}

For each remaining row select the cheaper side, preferring the
higher rank in a tie. If this is the negative side, its necessary
marked count for an excess is \(269-y-L(v,w)\), and symmetrically
for the positive side. Only now sort the six coefficients, writing
their digits in increasing order with leading zeros suppressed.
Call the resulting integer the signature. Group by selected rank,
cost and signature, taking the minimum necessary count in each
group. This operation can only weaken the test.

\begin{table}[tb]
\caption{Rows remaining after Lemma~\ref{lem:shift}, by total outward cost.}
\label{tab:rows}
\centering
\begin{tabular}{crrr}
\toprule
Parent rank & \(a+b=46\) & \(a+b=47\) & \(a+b=48\)\\
\midrule
5 & 0 & 0 & 12\\
6 & 0 & 0 & 150\\
7 & 0 & 0 & 366\\
8 & 24 & 48 & 678\\
\bottomrule
\end{tabular}
\end{table}

The all-budget join gives the 1,278 rows in Table~\ref{tab:rows};
no smaller cost sum survives. In particular it covers all histories
with 64 partnerships, which have \(a+b=48\). The grouped tests
appear in Table~\ref{tab:tests}. The reporting floor in the table
is at most the smallest necessary count in the row.

\begin{table}[tb]
\caption{The 59 tests. A signature is a sorted list of six
coefficients with initial zeros omitted. The last column lists all
signatures reaching the reporting floor in the search.}
\label{tab:tests}
\centering
\small
\begin{tabular}{crrl l}
\toprule
Rank & Cost & Floor & Required signatures & Found\\
\midrule
2 & 18 &100 & \(3\) & none\\
3 & 14 & 75 & \(3,4\) & \(46\)\\
3 & 16 & 85 & \(3,4,16,36\) & \(44,46,1111\)\\
3 & 18 & 97 & \(3,4,6,16,36\) & none\\
3 & 20 &108 & \(3,4,6,16,36\) & none\\
3 & 22 &119 & \(3,4,6,16\) & none\\
3 & 24 &126 & \(3,4,6,16\) & none\\
4 & 16 & 85 & \(3,4,14,16,36\) & \(66\)\\
4 & 18 & 97 & \(3,4,6,16,36\) & \(66\)\\
4 & 20 &108 & \(3,4,6,16,36\) & \(66\)\\
4 & 22 &119 & \(3,4,6,16,36\) & none\\
4 & 23 &126 & \(3,6\) & none\\
4 & 24 &126 & \(1,2,3,4,6,11,13,14,16,34,36,111\) & none\\
\bottomrule
\end{tabular}
\end{table}

\section{Exhaustion of the marked histories}\label{sec:search}

\begin{proposition}\label{prop:search}
No history in a required signature class in Table~\ref{tab:tests}
reaches its reporting floor at the indicated rank and cost.
\end{proposition}
\begin{proof}
We give the enumeration and its completeness checks. The source
is \texttt{cut-chain-fast.cpp} with \texttt{marked-side.hpp}
in~\cite{archive}. The initial partners are the identity and the
four pending swaps are \(01,23,45,67\). This fixes labels only.
The outward cost limits are 18 for rank two and 24 for ranks three
and four.

\smallskip
\noindent\emph{Generating advances.}
At each step choose at least two pending swaps. Execute the chosen
swaps, try every word of intermediate cycles on the changed men
within budget, and then choose a fresh pairing of those men as
the new pending swaps. Keep the unchosen swaps pending. After the
required number of advances execute all pending swaps and try every
fresh tail within budget, including the empty tail.

To see coverage, fix a maximal chain of cuts. In the difference
of two consecutive heads, the changed old swaps may be placed
first. No unchanged participant occurs in the difference.
The intermediate events hence permute only the current partners
of the changed men. The next marked swaps may be placed after
these events. Repeating this construction realizes a linear
extension of the given history in the search.

An arc \(i\to j\) means that man \(i\) has never met the current
partner of man \(j\). A legal exchange is exactly a directed simple
cycle. Enumerate it starting at its least vertex and trying all
orders of larger vertices. Update by permuting the corresponding
columns and deleting the diagonal. For a fresh pairing, choose
the first unpaired man and try every remaining man joined to him
in both directions.

\smallskip
\noindent\emph{Budget and symmetry tests.}
Reserve four participations per remaining advance. If a man has
already met \(d\) partners, he can participate in at most
\(\min(q,7-d)\) changed sets in \(q\) future advances, since one
partnership is reserved for the final cut. Their sum must reach
\(4q\). Before a replacement pairing each changed man and woman
needs at least one fresh partner in the group. Anyone moving in
an intermediate cycle needs at least two, one for the cycle and
one for the replacement swap.

The group preserving the initial pairs has order \(2^4 4!=384\).
Minimize each successive key, consisting of the changed set, the
ordered intermediate cycles and the replacement pairing, under
the stabilizer of earlier keys. Disjoint advances commute, as do
adjacent disjoint tail events. Taking a lexicographically least
representative under relabelling and these commutations justifies
discarding inversions that can be removed by commuting. An
intermediate swap antichain covering the changed participants,
together with unchanged marks, would contradict the cover
property. A second run omits this rejection and both commutation
tests.

\smallskip
\noindent\emph{Bounding a tail.}
Let \(F(U)\) count prefix ideals whose omitted events use only
men of \(U\), initially one for every \(U\). Appending a support
\(X\) gives
\[
 F'(U)=F(U\setminus X)+\mathbf 1_{\{X\subseteq U\}}F(U).
\]
Inclusion requires every earlier event on \(X\) to be present,
whereas omission requires \(X\subseteq U\). Write \(V\) for the
set of all eight men. For extra cost \(d\), the final count is at
most
\begin{equation}\label{eq:tail}
 F(V)+(2^{\lfloor d/2\rfloor}-1)
        \max_{\substack{D\subseteq V\\ |D|=2}} F(V\setminus D).
\end{equation}
Indeed, fix a nonempty subset of selected tail events. The first
one requires all prefix events on at least two of its participants.
The subset determines at most one extension per prefix ideal, and
the tail has at most \(\lfloor d/2\rfloor\) events. Prune only if
\eqref{eq:tail} falls short at every remaining tested cost.

\smallskip
\noindent\emph{Testing completed words.}
Reconstruct the transitive shared-men order, enumerate all swap
antichains covering the men and compute the longest chain of their
strict heads under inclusion. This tests actual rank even if a
tail introduced further cuts. To compute a pair coordinate,
discard the marks, then discard events outside that pair and
all their successors. At most four events remain, since there
were only eight fresh local partnerships. Count their ideals by
subsets. A separate checker enumerates ideals of the whole word
directly, identifies heads at which four swaps are available and
recomputes the pair histogram.

The primary runs visit \(1\,026\,624\), \(6\,998\,982\) and
\(167\,384\) tail prefixes at ranks two, three and four.
The less pruned runs visit \(1\,818\,898\), \(17\,015\,780\)
and \(328\,083\), respectively. Both produce the last column
of Table~\ref{tab:tests}, disjoint from the required signatures
in every row. The programs reject an incomplete traversal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eight}]
A profile with at least 269 stable matchings yields a history
with at least 269 ideals. Proposition~\ref{prop:inputs} restricts
its rank to five through eight. The reduction of
Section~\ref{sec:reduction} either bounds the count by 262 or
forces a test contradicted by Proposition~\ref{prop:search}.

For the reverse inequality label each shore by \(0,\ldots,7\).
Men rank partners by increasing bitwise exclusive-or of the labels
and women by decreasing exclusive-or. These lists are strict and
complete. Denote exclusive-or by \(\oplus\).
For a permutation \(\pi\), a blocking pair exists exactly
when some \(i,j\) satisfy
\[
 i\oplus \pi(j)<i\oplus \pi(i),
 \qquad j\oplus \pi(j)<i\oplus \pi(j).
\]
Testing all \(8!=40\,320\) permutations gives exactly the 268
listed in the archive. This also recovers the lower bound
from~\eqref{eq:rec}.
\end{proof}

\section{A bound at larger powers}\label{sec:large}

The convolution~\eqref{eq:conv} does not require the same
partition of the units on the two sides. This gives a useful
extension even when the partitions cross.

\begin{theorem}\label{thm:large}
Let \(n=2^k\), \(k\geq4\), and suppose a history admits a cut of
\(m=n/2\) swaps. On each side suppose the units can be partitioned
into blocks of at most four units, each outward event using men
from just one block. Each block of four units may use at most 29
outward participations, excluding the marks. The two partitions
may be chosen independently. Then
\[
 I(W)<195472^{\,n/16}\leq a_k.
\]
\end{theorem}

For a block of \(j\) units write \(H(T)\) for its outward count
on \(T\). Put \(t=3/10\) and define
\[
 E(H)=\sum_{T\subseteq[j]}t^{2|T|-j}H(T)^2.
\]

\begin{lemma}\label{lem:energy}
Under the hypotheses of Theorem~\ref{thm:large}, every block
satisfies \(E(H)^8<195472^j\).
\end{lemma}
\begin{proof}
For one and two units the bounds are \(t^{-1}+t\) and
\(t^{-2}+2+49t^2\), respectively. For three units, let \(h\)
be the full count and \(p_1,p_2,p_3\) the three pair counts.
The six-person frontier of~\cite{archive} bounds
\((p_1,p_2,p_3;h)\), up to permutation, by one of
\[
 (1,1,4;26),\quad(1,1,5;25),\quad
 (1,1,7;19),\quad(2,2,2;38).
\]
Thus \(t^{-3}+3t^{-1}+t\sum_i p_i^2+t^3h^2<90\).

For four units write \(v_D=H(D)-1\) on the six pairs,
\(s=\sum_D v_D\), \(a=\sum_{|T|=3}H(T)\),
\(b=\sum_{|T|=3}H(T)^2\) and \(h=H([4])\).
Let \(B(c)\) denote the unrestricted order-eight cost bound in
\texttt{joint-cut.txt}. For cost at most \(c\),
\begin{equation}\label{eq:energy}
 a-3-s\leq h\leq\min\{B(c),B(c+8)-11-s-a\}.
\end{equation}
Indeed the triple sum counts the empty ideal four times, each
two-unit ideal twice and each three-unit ideal once. The marked
sum in~\eqref{eq:P} is \(11+s+a+h\). At \(c=29\) the two budget
bounds are \(118\) and \(163\), respectively.

We detail the finite maximization of the remaining expression.
For each feasible pair vector let \(d_v\) be the maximum cost of
its two-unit prefix. For each triple \(T\) try integer values \(y\)
from \(1+\sum_{D\subset T,\ |D|=2}v_D\) up to the corresponding
six-person frontier bound. Give \(y\) the least cost at which a
row of the six-person budget frontier dominates its three pair
counts and \(y\). The sum of these four minimum costs is at most
\(c+d_v\). Each event with two causal units occurs in two triple
histories, each with three in one, and each with four in none.

Starting with total and cost zero, add a triple at a time. For a
given new total and cost, retain the largest previous sum of
squares plus \(y^2\). This loses no upper bound since the remaining
choices depend only on the triple and \(v\). Use the largest
permitted \(h\) in~\eqref{eq:energy}, discarding inconsistent
rows. The integer calculation in \texttt{marked-energy.py} gives
\[
 t^{-4}+4t^{-2}+\sum_D(1+v_D)^2+t^2b+t^4h^2
 \leq \frac{333666649}{810000}<420 .
\]
The four stated bounds satisfy the claimed inequalities by
integer comparison.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Weight \(H_+(T)\) in~\eqref{eq:conv} by \(t^{|T|-m/2}\) and
\(H_-(T^c)\) by the reciprocal. The exponents cancel in every
summand. By Cauchy--Schwarz and independence within each
partition, \(I(W)^2\) is at most the product of the energies
over the blocks of both partitions. Their sizes sum to
\(2m=n\), so Lemma~\ref{lem:energy} gives \(I(W)^{16}<195472^n\).
Finally \(a_4=195472\) and~\eqref{eq:rec} implies
\(a_{i+2}\geq a_{i+1}^2\) whenever \(a_{i+1}\geq a_i^2\).
Induction proves the second inequality.
\end{proof}

\section{Limitations and reproducibility}

Theorem~\ref{thm:large} does not address histories with no full
swap cut or with no qualifying decomposition. At cost 30 the
relaxation in Lemma~\ref{lem:energy} already exceeds the required
threshold. Moreover no single weight of this form is sharp on
the canonical order-sixteen middle cut. There the two boundary
functions agree. Their values on the empty set, a singleton, a
seven-set and the full set are \(1,1,20^2,268^2\), respectively,
by the two independent order-eight blocks. Equality in
Cauchy--Schwarz would force both \(t^8=268^{-2}\) and
\(t^6=20^{-2}\), which are inconsistent. Sharper estimates
must retain more of the complementary dependence or use another
argument.

The computational archive~\cite{archive} includes the rankings,
matching list, input bounds and programs. The file \texttt{marked-cut.md} gives
the replay instructions. The two traversals share
the fresh-cycle generator. A computational review
also replayed the earlier saturated join and checked the grouping
over all cost splits. The upper bound depends on the correctness
of the earlier finite lemmas and the exhaustive programs. Lean
4.33.1 checks the distinct assignment list and its blocking tests,
the marked-bound arithmetic and the 59 final inequalities. It does
not certify the enumeration or establish the upper bound in the
upstream formal model.

The results
have not undergone external peer review.

\end{document}